\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathcal P}
\newcommand{\E}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\n}{\mathfrak n}
\newcommand{\hh}{\mathfrak h}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\diff}{\mathrm d}
\newcommand{\Om}{\Omega^1}
\newcommand{\fieldder}[1]{\operatorname{Der}_{#1}(\C,\C)}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\ecl}{ecl}
\DeclareMathOperator{\edim}{edim}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Stab}{Stab}

\title{Relative Schanuel over implicit period fields and periods over exponential algebraic closure}
\author{Christopher D. Long}
\date{2 January 2027}
\hypersetup{pdftitle={Relative Schanuel over implicit period fields and periods over exponential algebraic closure},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We study two changes of field in the relative Schanuel problem. Assuming the joint comparison for ordinary periods of Long and Le Blanc, we prove the relative differential rank formula over fields generated by isolated solutions of ordinary period equations, including equations in selected Betti columns. For two such fields we compute the transcendence degree of their intersection using Lie brackets. In the other direction, we compute the loss of geometric monodromy over the exponential algebraic closure of the ordinary periods by testing units on a single finite cover. Applications include exponential algebraic independence of modular values under iteration, a formula for abelian path periods and linear disjointness of two towers.
\end{abstract}

\section{Introduction}
Let $k=\overline{\Q}\subset\C$. Denote by $\Pp$ the algebraic closure in $\C$ of the fraction field of the ring of ordinary Kontsevich--Zagier periods. Write $\E=\ecl(\Pp)$ for exponential algebraic closure in the complex exponential field. Thus $\E$ contains every value obtained from ordinary periods by finitely many field operations, algebraic equations, exponentials and logarithms. It also contains the coordinates of nonsingular solutions of systems of exponential polynomial equations over $\Pp$. We use all branches of logarithms.

Under the comparison specified below, the two fields play different roles even for a single path. For $y=\pi$ the integral from $1$ to $y$ of $\diff t/t$ contributes one transcendence degree over $\Pp$ and zero over $\E$. For a path from the origin on a fixed elliptic curve over $k$ to a point with $x$-coordinate $\pi$, the two new comparison entries contribute two over \emph{both} fields. Which directions disappear, and how can one recognize them before computing any of the period values?

Our arithmetic input is the joint comparison stated in Section~\ref{sec:input}. All conclusions about numerical periods use that input, unless specified otherwise. We use the case over $k$ of \cite[Propositions 7.1 and 7.2]{mixed}, where the external assumption is \cite[Theorem 7.6(ii)]{zp} in the setting described there. We separate the field-theoretic steps from this input. We do not reprove the external comparison.

\subsection{The two changes of field}
For an algebraically closed $B\supseteq\Pp$ put
\[
 D_B=B\cap\log B^\times,\qquad
 \omega_B(a)=\diff a-\frac{\diff(e^a)}{e^a}\in\Om_{\C/B},
 \qquad \LL=\log k^\times.
\]
Write $r_D(z)$ for the dimension of the rational span of a tuple $z$ modulo a rational subspace $D$ of $\C$. Theorem~\ref{th:implicit} gives
\begin{equation}\label{eq:rs}
 \trdeg_B B(z,e^z)\ \ge\ \rk_\C\{\omega_B(z_i)\}_i
      = r_{D_B}(z).
\end{equation}
The fields $B$ include the following examples. In an algebraic family choose a local marking and solve polynomial equations over $\Pp$ in the parameters and some columns of the period matrix. At an isolated solution retain the parameters and the specified columns. Take the algebraic closure over $\Pp$ and iterate. The equations need not have a nonsingular Jacobian. The field $\Pp$ itself gives the case $D_{\Pp}=\LL$. We also compute $B\cap\E$ and prove linear disjointness over the intersection.

In the other direction take a mixed Nori motive $M$ over a finitely generated $K/k$ contained in $\E$. Let $C_M$ be a full comparison matrix and $G$ the connected geometric monodromy group. Theorem~\ref{th:loss} gives
\begin{equation}\label{eq:main}
 \trdeg_{\E}\E(C_M)=\edim_{\Pp}(C_M)=\dim G-c .
\end{equation}
Here $\edim$ denotes dimension for exponential algebraic closure. The integer $c$ is the rank of the units, modulo constants, whose winding characters factor through $G$ on one finite cover with connected monodromy. It vanishes for semisimple $G$, and also when the monodromy extends over a smooth proper model. Two lower bounds with possibly different corrections hold for arbitrary $K$.

For a concrete application, define either $t_n=i e^n$ for $n\ge1$, or
\[
 t_1=ie,\qquad t_{n+1}=i\exp(j(t_n)).
\]
In each case the entire family
\[
 \big\{j(t_n),j'(t_n),j''(t_n): n\ge1\big\}
\]
is exponentially algebraically independent over $\Pp$, hence algebraically independent over $\E$. In the recursive example the arguments after the first are themselves outside $\E$.

\subsection{Prior results and scope}
The relative rank formula and the restriction of exponential algebraic closure were studied in \cite[Theorems 1.1, 7.4 and 8.2, Corollary 8.3]{rs}. The unrestricted ordinary-period case there used a fixed comparison through Hypothesis G. Here it is a specialization of the later mixed comparison \cite{mixed}. That comparison already treats iterated ordinary period fields. The further issues are selection of period data, intersections after selection and the effect of exponential closure on moving periods. The geometric monodromy interpretation comes from Bakker and Tsimerman \cite[Section 4.5]{bt}. Our intersection calculation uses the field theorem of Ash and Rosenthal \cite{ash}.

For modular and abelian examples, Goel gives joint inequalities with exponentials in \cite[Theorem 1.1]{goelj}, \cite[Theorem 1.1]{goela} and \cite[Theorem 1.1]{goele}. Long and Le Blanc \cite[Theorem 1.1]{ell} give the joint differential calculation over the abelian and one-motive period fields with multiple zeta values. We use their Legendre calculation. The exponential derivation argument would already apply over those smaller fields. We work over all ordinary periods, allow the implicit fields above and compute the correction for mixed systems. Our derivations respect the ordinary exponential. The closure for the modular function studied in \cite{eterovic} uses a different chain rule.

Cheng et al.\ \cite{cheng} proved conditional disjointness of exponential and logarithmic towers from the algebraic numbers. Broudy and Eterovi\'c \cite[Theorem 4.2]{be} allow initial fields from convenient tuples. For related semi-abelian questions see Bertolin, Philippon, Saha and Saha \cite{bpss}. The towers in \cite{towers} are built by solving exponential equations with a bound on each step. Our tower calculation begins with $\Pp$ and permits additional implicit period equations. Section~\ref{sec:limits} separates the question about Euler's constant from the regular geometric results.

\section{Joint comparison and logarithms}\label{sec:input}
\subsection{Geometric input}
We recall the precise form needed from \cite[Sections 2, 5 and 7]{mixed}. Work with sums of twisted cohomology systems $H^r(A/S)(i)$ of smooth affine families of relative dimension $r$ over a smooth integral $k$-base, with relative smooth projective compactification and simple normal crossings boundary after shrinking. Use the level and Tate conventions there. One can work on the smooth locus of the irreducible $k$-locus of a parameter tuple $x$, take products, add unused parameters and lift to finite \'etale covers. We call these \emph{geometric systems}. We use algebraic de Rham frames over the base, rational Betti markings, and the Betti-to-de Rham direction. A family specified in the opposite direction can be inverted. All comparisons below are local on a marked chart.

Write $C(x)$ for the matrix at $x$, $\n_X$ for the rational Lie algebra of the Zariski closure of Betti monodromy on the smooth $k$-locus, and $A$ for the connection matrix, so that $\diff_{\rm an}C=-AC$. For $D\in\fieldder{\Pp}$ define
\begin{equation}\label{eq:delta}
 \Delta_X(D)=C(x)^{-1}\bigl(D(C(x))+A_x(Dx)C(x)\bigr).
\end{equation}
The first term differentiates numbers. The second subtracts the variation predicted by analytic continuation. Our comparison input is
\begin{equation}\label{eq:comparison}
 \Delta_X(\fieldder{\Pp})=\n_X\otimes_\Q\C
 \qquad\text{for every finite joint system }X .
\end{equation}
For a joint system one takes the joint $k$-locus of all parameters, with its own monodromy. Each projection to an original system is onto at Lie algebra level. Indeed a dominant morphism of smooth irreducible varieties has finite-index image on fundamental groups, by a generically finite multisection, restriction to a finite \'etale open and surjectivity on filling back the omitted locus. The same observation applies to finite level changes.

We use the descent of \cite[Proposition 7.2]{mixed} for a mixed Nori motive $M$ over a finitely generated $K/k$ embedded in $\C$. On a smooth model with coordinates generating $K$, take a geometric generator $V$ as in \cite[Sections 4--6]{mixed}. Project $\Delta_V$ by the Lie map on geometric monodromy induced by the tensor subquotient giving $M$. The resulting $\Delta_M$ is onto $\Lie(G)_\C$, where $G$ is the identity component of the algebraic Betti monodromy group of $M$. It is a finite linear combination, entry by entry, of field differentials evaluated on $D$. This construction commutes with adjoining further geometric systems. Indeed one takes the same generator on the joint base and projects the joint monodromy by the same rational Betti tensor maps. When $D$ kills $K$, one has
\begin{equation}\label{eq:quotient}
 D(C_M)=C_M\Delta_M(D).
\end{equation}
In fact the corresponding identity on $V$ passes through tensors and duals and then through subquotients, since the de Rham maps are defined over $K$. We only use this matrix identity on derivations killing $K$. Thus we do not need to differentiate a choice of splitting for a moving subquotient.

\subsection{Kummer systems}
Put $T=2\pi i$. For $y=e^a\ne1$, use the path from $1$ to $y$ on $\Gm$ with logarithm $a$. In the loop and path basis the comparison and its discrepancy are
\[
 \begin{pmatrix}T&a\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}0&\omega_{\Pp}(a)(D)/T\\0&0\end{pmatrix}.
\]
The geometric presentation by the suspension $uv=(w-1)(w-y)$ with $w\ne0$ and the connection are given in \cite[Section 3]{ell}. If $y=1$ the argument is in $\Q T$ and the discrepancy is zero. The entries on a tuple of paths are translations in these coordinates.

For any tuple $a$, the monodromy on the paths has dimension $r_{\LL}(a)$. Indeed, on the $k$-locus of the endpoints the constant monomials are exactly the rows $m\in\Z^s$ with $m\cdot a\in\LL$. The divisor matrix of the endpoint functions on a smooth projective model has precisely this rational kernel after clearing denominators. Small loops around general points of the boundary give its rows as winding vectors. Conversely constant monomials have zero winding. Taking logarithms of algebraic endpoints gives $\LL\subset\Pp$, so \eqref{eq:comparison} proves \eqref{eq:rs} over $\Pp$ with $D_{\Pp}=\LL$. In particular $e$ is transcendental over $\Pp$ by Hermite--Lindemann.

\subsection{Derivations and finite support}
In $\Om_{\C/\Pp}$ use the subspaces
\[
 V(S)=\spn_\C\{\diff s:s\in S\},\qquad W(U)=\spn_\C\{\omega_{\Pp}(u):u\in U\}.
\]
Algebraic closures are taken in $\C$. The kernel on passing to differentials over $B\supseteq\Pp$ is $V(B)$. Every functional on finitely many differentials that respects their relations extends to a derivation, by extension of a vector space basis. The same holds for an infinite list if every finite prescription is consistent. In particular, prescribing a fixed value on $\Delta_M$ while killing infinitely many forms reduces to every finite set of those forms.

An exponential derivation satisfies $D(e^x)=e^xD(x)$ for every $x$. By Kirby's theorem \cite[Theorem 1.1]{kirby}, $\ecl(S)$ is the common kernel of exponential derivations killing $S$. It is an algebraically closed field closed under exponentials and all logarithms. For $S\supseteq\Pp$ the dimension $\edim_S(b)$ of a tuple in this pregeometry is the rank of its differentials modulo $V(S)+W(\C)$, by linear duality and the criterion applied successively to the coordinates. For fields or infinite lists take suprema over finite tuples. In particular
\[
 \edim_{\Pp}(b)\le \trdeg_{\E}\E(b).
\]
We shall also use
\begin{equation}\label{eq:eclspan}
 V(\ecl(S))=V(S)+W(\ecl(S)).
\end{equation}
The right side is contained in the left by exponential closure. Conversely take a nonsingular system of exponential polynomials over the parameters witnessing membership in $\ecl(S)$. All its solution coordinates and the values of all subexpressions belong to $\ecl(S)$. Modulo the right side ordinary differentiation therefore obeys the exponential chain rule on these expressions. The invertible Jacobian forces every coordinate differential to vanish in the quotient. This also follows by the flattening argument in \cite[Section 7]{rs}.

\section{The correction from units on a single cover}\label{sec:units}
Choose a smooth integral model $S_0/k$ of $K$ where the system of $M$ is defined. Fix a connected finite \'etale cover $S\to S_0$ on which the algebraic monodromy is connected, and an embedding $k(S)\hookrightarrow\C$ extending $K$. For example take the subgroup mapping to the identity component. This cover is available over $k$ by Riemann existence \cite[Expos\'e XII, Th\'eor\`eme 5.1]{sga} and invariance of the geometric fundamental group under algebraically closed extension in characteristic zero \cite[Theorem 1.1]{land}. Write $\rho:\pi_1(S(\C))\to G(\Q)$ for the resulting monodromy with a base point understood. For $f\in\mathcal O(S)^\times$ let
\[
 w_f(\alpha)=\frac1{2\pi i}\int_\alpha\frac{\diff f}{f}.
\]
We say that $f$ contributes if $w_f=\chi_f\circ\rho$ for an algebraic group homomorphism $\chi_f:G\to\Ga$ over $\Q$. Such a homomorphism is unique by density. For $H=\E$ or $\C$ define
\[
 U_H=\{f\in\mathcal O(S)^\times:f(x)\in H^\times,\ f\text{ contributes}\}/k^\times,
 \qquad c_H=\rk_\Z U_H ,
\]
where $x$ denotes evaluation by the chosen embedding. These are finite ranks. Divisor orders on a smooth projective compactification inject $\mathcal O(S)^\times/k^\times$ into the free group on finitely many boundary components. In particular the winding homomorphism is injective modulo constants. A linear combination of the differentials $\diff\chi_f$ vanishes over $\Q$ only for the corresponding relation among units modulo constants, since a homomorphism from a connected group with zero differential is trivial in characteristic zero.

\begin{theorem}\label{th:loss}
For a mixed motive $M$ and $K$ as above,
\begin{align}
 \trdeg_{\E}\E K(C_M)&\ge\dim G-c_{\E},\label{eq:tr}\\
 \edim_{\Pp}(K,C_M)&\ge\dim G-c_{\C}.\label{eq:ed}
\end{align}
In each line the right side is the exact dimension of the image under $\Delta_M$ of, respectively, all $\E$-derivations and all exponential derivations over $\Pp$. In particular the integers do not depend on the chosen model and cover. If $K\subseteq\E$, both bounds are equalities and $c_{\E}=c_{\C}$. If $G$ has no nonzero algebraic homomorphism to $\Ga$, or the local system extends to a smooth proper compactification of $S$, both corrections vanish.
\end{theorem}

\begin{proof}
Fix $H$ as above. We impose $\omega_{\Pp}(u)(D)=0$ for all $u\in H$. By \eqref{eq:eclspan} for $S=\Pp$ these are exactly the constraints for $\E$-derivations when $H=\E$. When $H=\C$ they define exponential derivations over $\Pp$.

\smallskip\noindent\emph{Finite lists.}
Take finitely many paths with endpoints $a_j\in H^\times$. By taking a basis modulo $k^\times$ in their rational span, we may suppose them multiplicatively independent modulo $k^\times$. The logarithm forms change by rational linear combinations, since $\omega_{\Pp}$ kills $\LL$. On the joint locus over $k$, write $\mathfrak g=\Lie G$ and let
\[
 \mathfrak h\subseteq\mathfrak g\oplus\Q^s,\qquad
 J=\{v\in\Q^s:(0,v)\in\mathfrak h\}
\]
be the rational joint monodromy Lie algebra and its vertical path space. Both projections of $\mathfrak h$ are onto. By \eqref{eq:comparison} and descent, the constraints on a target $b\in\mathfrak g_\C$ are exactly $(b,0)\in\mathfrak h_\C$. Given a lift $(b,v)$, this says $m v=0$ for every integral row $m$ annihilating $J$. Such rows span its annihilator, by rationality.

For each nonzero such row, $y=\prod a_j^{m_j}$ is nonconstant. The projected Lie algebra on $M$ and the path to $y$ is the graph of a rational functional on $\mathfrak g$. It can be computed on $K(y)$, by dominance from the joint locus. If $y$ were transcendental over $K$, its locus with the base would be the product with $\Gm$, giving an independent path direction. Hence $y$ is algebraic over $K$.

\smallskip\noindent\emph{Descent to the fixed cover.}
Take a finite Galois extension $L/k(S)$ containing $y$. After shrinking to an open of $S$ take its connected Galois cover $S_L$ on which $y$ is a unit. Denote the algebraic joint group there by $J_y\subseteq G\times\Ga$. Its projection to $G$ is surjective with zero Lie kernel. The kernel is an algebraic subgroup of $\Ga$ and is therefore trivial. In characteristic zero the projection is an isomorphism, so $J_y$ is the graph of an algebraic homomorphism $\chi:G\to\Ga$ over $\Q$. In particular the functional just found is $\diff\chi$, in winding coordinates.

Deck transformations act on the subgroup of the fundamental group by conjugation up to inner automorphisms. As $\chi$ is conjugation invariant, $w_{\sigma y}=w_y$ on $S_L$ for every deck transformation $\sigma$. The divisor argument on a compactification gives $\sigma y/y\in k^\times$. Hence $f=N_{L/k(S)}(y)$ is a constant multiple of $y^{[L:k(S)]}$ and belongs to $H$ at the chosen point. Its winding agrees with $[L:k(S)]\chi\circ\rho$ on the open of $S$, since the equality holds on a finite-index subgroup and the target is torsion free. At any omitted prime divisor inside $S$ a small loop has trivial $M$-monodromy. Its winding is the order of $f$, which is therefore zero. Normality gives $f\in\mathcal O(S)^\times$. The winding equality descends to $S$ by surjectivity on fundamental groups. This proves that every finite constraint is a linear combination of those from $U_H$.

\smallskip\noindent\emph{Converse and dimensions.}
Each $f\in U_H$ gives the indicated constraint by adjoining its own path on $S$. Its logarithm belongs to $H$. As passing to a finite cover preserves the Lie algebra, the condition also holds on the original joint locus. The finite-support argument of Section~\ref{sec:input} now identifies the image with the common kernel of the $\diff\chi_f$. Its codimension is $c_H$ by the independence proved above.

In the winding convention the path coordinate of a discrepancy is $\omega_{\Pp}(u)(D)/T$, so the same nonzero scalar occurs on all path components. The image factors through restriction to $K(C_M)$ by \eqref{eq:quotient} applied to the difference of two derivations. This proves both inequalities by differential rank. If $K\subseteq\E$, all the units are evaluated in $\E$ by algebraic closedness, and the allowed derivations kill $K$. Equation~\eqref{eq:quotient} gives equality of ranks because $C_M$ is invertible. Finally, if the system extends to a smooth proper compactification, every boundary loop acts trivially and every contributing unit has zero divisor there.
\end{proof}

\noindent
Thus one can work in $H^1(S(\C),\Q)$ and intersect the winding span of the permitted units with the span of the pullbacks of algebraic additive characters. This is a finite-dimensional description. It does not provide a decision procedure for membership of a unit value in $\E$.

\subsection{Two tests of the correction}
For $M$ the path to $\pi$ over $k(\pi)$, the unit coordinate on $\Gm$ contributes and $c_{\E}=c_{\C}=1$. The two corrections need not agree. Choose $a\in\C\setminus\E$ with $a\ne0$, which is possible since $\Pp$ is countable and the nonsingular zeros of each given square analytic system are discrete among nonsingular zeros. Use the path to $a$ over $k(a)$. On $\Gm$ the unit coordinate contributes, but no nonzero power has value in $\E$, so $(c_{\E},c_{\C})=(0,1)$.

Passing to connected monodromy is essential. Over $k(t)$ with $t=e$, put $s^2=t$, $y=(s-1)/(s+1)$. View the path pair over $k(s)$ by composition of its structure morphism with $\operatorname{Spec} k(s)\to\operatorname{Spec} k(t)$. After base change the two blocks are the paths to $y$ and $y^{-1}$. Over $S_0=\mathbb P^1\setminus\{0,1,\infty\}$ the double cover has one connected translation direction, with coordinates $(v,-v)$. Its deck involution negates that direction. No invariant winding from a base unit detects it, whereas $y$ is a contributing unit on the cover. Here $c_{\E}=1$.

\subsection{Abelian paths}\label{sec:abelian}
\begin{corollary}\label{cor:abel}
Let $A/k$ be an abelian variety and $p\in A(\E)$. Let $X\subseteq A$ be its $k$-locus and let $A_X$ be the abelian subvariety generated by $X-X$. In a comparison of the one-motive $[\Z\to A]$, $1\mapsto p$, write $b(p)$ for the column of abelian path integrals in an adapted de Rham basis over $K=k(p)$ and with a Betti lift of $1$, omitting the final unit entry. Then
\[
 \trdeg_{\E}\E(b(p))=\edim_{\Pp}(b(p))=2\dim A_X .
\]
This includes joint path columns by taking products.
\end{corollary}
\begin{proof}
For $p=0$ the one-motive splits and both dimensions vanish. Otherwise the realization is relative homology $H_1(A,\{0,p\})$. The Betti extension is given by paths from $0$ to the moving point, with the homology of $A$ as its constant subspace. Transport around a loop changes a lift of $1$ by the homology class of that loop in $A$. On a smooth projective resolution $\widetilde X\to X$ this gives the translation representation induced by $\widetilde X\to A$. It extends over all of $\widetilde X$. The image on rational first homology is $H_1(A_X,\Q)$, since the map from the Albanese has image $A_X$ and the Albanese map induces an isomorphism on rational first homology. Restriction to a smooth dense open preserves the image. Its Zariski closure is the corresponding vector group. Apply Theorem~\ref{th:loss} with $K=k(p)$. The other entries are constant periods or in $K$ in adapted frames, and a change of lifts adds constant periods.
\end{proof}

\noindent
In particular the two entries at any nonalgebraic $\E$-point of a fixed elliptic curve over $k$ are exponentially algebraically independent over $\Pp$. The monodromy here is abelian and nonzero. The absence of loss comes from extension over the proper variety.

\section{Implicit fields and selected period data}\label{sec:implicit}
\subsection{Isolation}
Fix a geometric system as in Section~\ref{sec:input}. Write $L$ for the ambient product of general linear groups of the frames. Let $q$ be a rational point of a smooth algebraic $L$-space over $\Q$. Examples are a tuple of rational Betti vectors, a flag, a tensor, and a full ordered basis. Consider the local period map
\[
 t\longmapsto (t,C(t)q).
\]
Use a chart and algebraic coordinates defined over $k$ on the target. A specified Betti vector gives its entire column in de Rham coordinates. A projective image can be recorded by ratios on an affine chart.

Suppose $x$ is an isolated point of the complex analytic solution set of finitely many polynomial equations over $\Pp$ in $t$ and $C(t)q$. We call
\[
 B_q=\acl\Pp(x,C(x)q)
\]
an implicit period field for these data. All parameters are retained, including any free coordinates. For a full basis write $B_X$. Products preserve isolation, as does restricting the base to the smooth $k$-locus of the parameter tuple. Finite successive steps are included. Indeed retain the earlier equations and all earlier data. Express later coefficients by adjoining auxiliary roots of polynomials over the earlier field of generators and clearing denominators nonzero at the point. With earlier data fixed these roots are locally isolated. Induction gives an isolated system over $\Pp$. Coordinates on finite level covers can be included in the same way. We call the field from a single finite system a finite implicit field, referring to the data, and also consider directed unions of such fields inside $\C$.

Write $\hh_q=\n_X\cap\Lie(\Stab_L(q))$ in rational Betti coordinates.

\begin{theorem}\label{th:implicit}
For an isolated system one has
\begin{align}
 \fieldder{B_q}&=\{D\in\fieldder{\Pp}:\Delta_X(D)\in(\hh_q)_\C\},\label{eq:kernel}\\
 \trdeg_{\Pp} B_q&=\dim\n_X-\dim\hh_q.\label{eq:obs}
\end{align}
Every such field and every directed union as above satisfies \eqref{eq:rs} for all finite complex tuples $z$. If $z$ is algebraic over $B(e^z)$, then
\[
 \trdeg_B B(e^z)=r_{D_B}(z).
\]
\end{theorem}
\begin{proof}
Put $p=(x,C(x)q)$ and let $W$ be its algebraic locus over $\Pp$ in the product of the base with the output chart. We can use the smooth $k$-locus of $x$ as base. The point $p$ is smooth on $W$ by genericity in characteristic zero. Its tangent space consists of restrictions of field derivations over $\Pp$, by separability and extension of derivations. Consider the holomorphic map
\[
 \Psi(t,\sigma)=C(t)^{-1}\sigma
\]
using the group action. At $p$ its differential on $W$ is the infinitesimal action of $\Delta_X$ on $q$. To see the rank near $p$, identify the output tangent at $\Psi(t,\sigma)$ with that at $\sigma$ by $C(t)$. The differential then sends $(v,w)$ to
\[
 w+(A_t(v))^\#_\sigma ,
\]
where $\#$ is the fundamental vector field of the left action. This bundle map is algebraic over $k$. On $TW$ the rank conditions are algebraic over $\Pp$. Since $p$ is generic over $\Pp$ on the irreducible variety $W$, the rank at $p$ is maximal and locally constant there.

The fiber $\Psi=q$ on $W$ is locally the intersection with the marked graph. It is isolated since $W$ satisfies all the given polynomial equations. The holomorphic constant-rank theorem now implies that the differential on $T_pW$ is injective, even when the original equations have singular Jacobian. This proves \eqref{eq:kernel}. The comparison \eqref{eq:comparison} gives \eqref{eq:obs}. The full frame case is the isolated case of \cite[Proposition 7.1]{mixed}.

Adjoin arbitrary test paths with logarithms $z_i$. By joint comparison and \eqref{eq:kernel}, the simultaneous image of their discrepancies over $B_q$ is obtained by intersecting the rational joint Lie algebra with the inverse image of $\hh_q$ and projecting to the path space, then complexifying. The common scalar $T$ does not affect the subspace. Thus all relations among $\omega_{B_q}(z_i)$ are spanned by rational ones.

For every algebraically closed $B$, one has $\omega_B(a)=0$ precisely for $a\in D_B$. Indeed the equality $\diff a=\diff y/y$, $y=e^a$, descends to $B(a,y)$ by separability. If $y$ is nonconstant, choose a divisor of nonzero order on a smooth projective model. The exact differential has residue zero and the logarithmic differential has residue the nonzero order, a contradiction. Thus $y\in B$, and $\diff a=0$ gives $a\in B$. By additivity this describes every rational relation. Counting differentials proves \eqref{eq:rs}. For a directed union each relation is witnessed at a finite stage by the description of $V(B)$. Finally choose a basis subtuple modulo $D_B$. The remaining exponentials are algebraic over these and $B$ by clearing denominators. The resulting upper bound agrees with \eqref{eq:rs} when $z$ is algebraic over $B(e^z)$.
\end{proof}

\subsection{Exact intersection with exponential closure}
The next argument applies to any algebraically closed extension of $\Pp$ inside $\C$ satisfying \eqref{eq:rs}.

\begin{theorem}\label{th:intersection}
Suppose $B$ satisfies \eqref{eq:rs}. For $S\subseteq B$ put $E_S=\ecl(\Pp\cup S)$ and $U=D_B\cap E_S$. Then
\begin{equation}\label{eq:intersection}
 B\cap E_S=\acl\Pp(S,U,\exp U),
 \qquad B\text{ and }E_S\text{ are linearly disjoint over }B\cap E_S .
\end{equation}
If $b=\trdeg_{\Pp}B<\infty$, then
\begin{align}
 \edim_{\Pp} B&=b-\dim_\Q(D_B/\LL),\label{eq:eb}\\
 \trdeg_{\E} B\E&=b-\dim_\Q((D_B\cap\E)/\LL).\label{eq:tb}
\end{align}
\end{theorem}
\begin{proof}
The rank over $\Pp$ identifies $W(\C)$ with $\C\otimes_\Q(\C/\LL)$ by $1\otimes\bar a\mapsto\omega_{\Pp}(a)$. Thus $W$ preserves intersections of rational subspaces containing $\LL$. The equality in \eqref{eq:rs} is equivalent to
\begin{equation}\label{eq:span}
 V(B)\cap W(\C)=W(D_B).
\end{equation}
Indeed the kernel on the left is computed by projecting path forms to $\Om_{\C/B}$ and applying the rank statement to each finite tuple. Thus, using \eqref{eq:eclspan} and $V(S)\subseteq V(B)$, we obtain
\[
 V(B)\cap V(E_S)=V(S)+W(U).
\]
This space contains the differential span of the intersection. It is itself contained in the differential span of $F=\acl\Pp(S,U,\exp U)$, and $F\subseteq B\cap E_S$. All three spaces agree. Every element of the intersection is therefore algebraic over $F$, giving the field equality. Modulo $V(F)$ the two differential spans intersect trivially. Hence every finite tuple in one field has the same transcendence degree over $F$ and over the other. Since $F$ is algebraically closed, this is equivalent to linear disjointness. Indeed a tuple's irreducible $F$-locus stays irreducible after base change, and a proper closed sublocus would have smaller dimension. Equations \eqref{eq:eb} and \eqref{eq:tb} follow by taking the respective quotients by $W(\C)$ and $V(\E)=W(\E)$.
\end{proof}

\noindent
For finite implicit fields we can calculate the two subtracted dimensions using Theorem~\ref{th:loss} on the full system. Retain only contributing characters with $\diff\chi_f(\hh_q)=0$. Their ranks for $H=\C,\E$ give the respective dimensions. Indeed the allowed discrepancy image in $\n_X/\hh_q$ is the projection of the common kernel of the characters, by \eqref{eq:kernel}. Its annihilator consists precisely of their linear combinations killing $\hh_q$. All spaces are rational and integral combinations correspond to products of units.

\section{Intersections of two implicit period fields}\label{sec:pair}
For fields generated by complete isolated systems, all algebraic dependence between the fields is explained by their intersection. For selected columns the failure of this assertion is measured by Lie brackets. We first give the algebraic ingredient with a proof to make the passage to relative fields explicit.

\begin{lemma}[Ash--Rosenthal intersection theorem]\label{lem:ash}
Let $F$ be of characteristic zero, $L/F$ finitely generated, and $L_1,L_2$ intermediate fields relatively algebraically closed in $L$. Then
\[
 \Der_{L_1\cap L_2} L
 =\Lie_F\langle\Der_{L_1}L,\Der_{L_2}L\rangle.
\]
The same holds for algebraically closed $L,L_1,L_2$ of finite transcendence degree over $F$.
\end{lemma}

\noindent
For the algebraically closed case see Ash and Rosenthal \cite{ash}. The relative version is recorded in \cite[after (12)]{cd}. The following proof uses iterated tensor products of fields.

\begin{proof}
Write $\mathcal D$ for the right side and $I=L_1\cap L_2$. By induction on bracket length using $a[X,Y]=[aX,Y]+Y(a)X$, the generated algebra is an $L$-space. Let $r=\dim_L\mathcal D$ and $W\subseteq\Om_{L/F}$ be its annihilator. For each $i$, $W$ lies in the $L$-span of $\diff L_i$. Use the differentials of a transcendence basis $b_j$ of $L_i/F$ and write a reduced row echelon basis of $W$ in them. For a row $\eta=\sum_j a_j\diff b_j$ and $X\in\Der_{L_i}L$,
\[
 \sum_j X(a_j)Y(b_j)=X(\eta(Y))-\eta([X,Y])=0
 \qquad (Y\in\mathcal D).
\]
The differentiated row belongs to $W$ and has zero pivot entries. It vanishes, hence every $a_j\in L_i$ by relative algebraic closedness.

Assume first $L/F$ finitely generated. For a word $w=i_1\cdots i_m$ on $\{1,2\}$ form
\[
 T_w=L\otimes_{L_{i_1}} L\otimes_{L_{i_2}}\cdots\otimes_{L_{i_m}} L,
 \qquad T_\varnothing=L.
\]
Each step uses the adjacent copies. The rings are domains by regularity of $L/L_i$, embedding at each step in the tensor product with the preceding fraction field. Let $J_w$ be the kernel from $L\otimes_F L$ into $T_w$ via the outer factors. Let $d_w$ be the transcendence degree of the fraction field of the image over the first $L$. Then $d_w\le r$. Indeed a derivation of $\operatorname{Frac}T_w$ killing the first copy annihilates $W$ on the last copy. Vanishing transfers across each step by the basis with coefficients and arguments in the common $L_i$ just constructed. Derivations of the endpoint field extend to the whole fraction field by separability, and are determined by restriction to the last copy. This proves the bound.

Choose $w$ maximizing $d_w$. Multiplication of the first two factors gives $J_{iw}\subseteq J_w$. These primes agree since a strict inclusion would strictly lower transcendence degree in a localization of a finite type $L$-algebra. For any finite list $b_j\in L$, take the row space
\[
 R=\{(a_j)\in L^s:\textstyle\sum_j a_j\otimes b_j\in J_w\}.
\]
Write $a_j=\sum_\ell d_\ell c_{\ell j}$ with $d_\ell$ independent over $L_i$ and $c_{\ell j}\in L_i$. Since $J_w=J_{iw}$ the relation holds in $L\otimes_{L_i} T_w$, so each $(c_{\ell j})_j$ belongs to $R$. Its reduced row echelon basis is thus defined over each $L_i$ and hence over $I$. Multiplying all tensor factors shows that any such basis row satisfies $\sum_j c_j b_j=0$. It follows that $J_w$ is the kernel of $L\otimes_F L\to L\otimes_I L$, since elements of $I$ also pass through all adjacent factors. Thus $\trdeg_I L=d_w\le r$. The reverse inequality follows from $\mathcal D\subseteq\Der_I L$.

For algebraically closed fields of finite transcendence degree take a finitely generated $L_0/F$ in $L$ containing transcendence bases for $L,L_1,L_2$ over $F$. Apply the first case to $L_0$ and $L_i\cap L_0$. Derivations extend uniquely through algebraic extensions. The extended vertical derivations kill $L_i$, and the $L$-span of the extended generated algebra contains all derivations killing $I$ since it already contains all derivations killing $I\cap L_0$. This proves equality.
\end{proof}

\begin{theorem}\label{th:pair}
Let $B_1,B_2$ be two finite implicit fields as in Theorem~\ref{th:implicit}. On the joint full system put $\n=\n_{12}$, and let $\hh_i$ be the inverse image in $\n$ of the corresponding stabilizer Lie algebra on block $i$. Set $\hh=\Lie_\Q\langle\hh_1,\hh_2\rangle$. Then
\begin{align}
 \trdeg_{\Pp}(B_1\cap B_2)&=\dim\n-\dim\hh,\label{eq:pair}\\
 \trdeg_{\Pp} B_1 B_2&=\dim\n-\dim(\hh_1\cap\hh_2).\label{eq:compositum}
\end{align}
The two fields are linearly disjoint over their intersection if and only if $\hh_1+\hh_2$ is a Lie subalgebra. This holds in particular when at least one observation is a full frame. It holds for directed unions of full implicit fields.
\end{theorem}
\begin{proof}
Let $L$ be the algebraically closed field of the full joint block over $\Pp$, including its parameters. The full system is isolated by the same equations. Over $L$ the form
\[
 \Theta=C^{-1}\diff C+C^{-1}AC
\]
on field derivations relative to $\Pp$ gives an isomorphism $\Der_{\Pp} L\to\n\otimes_\Q L$. Indeed it is defined over $L$, and after scalar extension to $\C$ this follows from \eqref{eq:kernel} and \eqref{eq:obs} for a full frame. The spaces of derivations killing $B_i$ correspond to $\hh_i\otimes_\Q L$ by the same argument. Here $A$ is pulled back by the parameter tuple on the joint locus. Flatness gives $\diff\Theta+\Theta\wedge\Theta=0$, by gauge transformation using $\diff A+A\wedge A=0$.

For $u\in\n$ denote by $D_u$ the derivation with $\Theta(D_u)=u$. Evaluating the last identity gives $[D_u,D_v]=D_{[u,v]}$. Thus the Lie algebra generated by the vertical spaces corresponds to $\hh\otimes_\Q L$, since brackets of variable multiples add only terms in the spans already present. Apply Lemma~\ref{lem:ash} with $F=\Pp$. The annihilator of the compositum is simply the intersection of the vertical spaces. Taking codimensions proves both formulas.

The difference between the sum of the two transcendence degrees and those of the compositum and intersection is therefore
\[
 \dim\hh-\dim(\hh_1+\hh_2).
\]
Vanishing is equivalent to linear disjointness over the algebraically closed intersection by the locus argument in Theorem~\ref{th:intersection}. A full observation has vertical ideal the kernel of a projection. The sum of an ideal and a subalgebra is a subalgebra. For unions, a finite list linearly independent over the final intersection remains so over every smaller intersection, and any proposed dependence uses only finite data.
\end{proof}

\subsection{Two columns on one Legendre curve}
Fix the Legendre parameter $\lambda=\pi$, isolated by $t-\pi=0$. The geometric Lie algebra is $\mathfrak{sl}_2$ by the two opposite unipotent local monodromies \cite[Lemma 5.1]{ell}. For the two separate comparison columns the stabilizers in this Lie algebra are opposite one-dimensional nilpotent subalgebras. They intersect trivially and their bracket supplies the diagonal direction. Each column therefore generates a field of transcendence degree two over $\Pp$, their compositum has transcendence degree three, and the intersection of their algebraic closures is exactly $\Pp$. The determinant gives a dependence even though there is no common transcendental element. Both individual fields still satisfy \eqref{eq:rs}.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Observations on this curve & $\dim\hh_i$ & $\trdeg_{\Pp}B_i$ & $\edim_{\Pp}B_i$\\
\midrule
One projective column & 2 & 1 & 1\\
One nonzero column & 1 & 2 & 2\\
Both columns & 0 & 3 & 3\\
\bottomrule
\end{tabular}
\end{center}
The last column agrees with the preceding one because a semisimple group has no additive characters. For a projective column the stabilizer is the subgroup preserving its line.

\section{Modular values under iteration}
Write $J(t)=(t,j(t),j'(t),j''(t))$ on the upper half-plane and use the usual normalized Eisenstein series. Derivatives here are ordinary complex derivatives.

\begin{theorem}\label{th:mod}
For a finite tuple of points let $m$ count the distinct $\GL_2^+(\Q)$-orbits among points with $j(t)$ transcendental over $\Q$. Then
\[
 \edim_{\Pp}\big(J(t):t\text{ in the tuple}\big)\ge 3m.
\]
For one representative $t_i$ of each counted orbit the same bound holds on the quadruples $(t_i,E_2(t_i),E_4(t_i),E_6(t_i))$. In either list of $m$ representative quadruples omit one coordinate per quadruple. If each omitted coordinate belongs to the exponential algebraic closure over $\Pp$ of the retained $3m$ coordinates together, then the retained coordinates are exponentially algebraically independent over $\Pp$.
\end{theorem}
\begin{proof}
Take Legendre parameters $\lambda_i$ for the representatives. Up to algebraic closure over $\Pp$, each quadruple generates the field of $\lambda_i$ and the full elliptic comparison matrix by \cite[Lemma 3.1]{ell}. For example with $\partial=(2\pi i)^{-1}\diff/\diff t$,
\[
 j=\frac{1728 E_4^3}{E_4^3-E_6^2},\qquad
 \partial j=-j E_6/E_4,\qquad
 E_4=\frac{(\partial j)^2}{j(j-1728)}.
\]
The Ramanujan equations recover $E_2$ from the second derivative, and the classical lattice formulas recover the periods and quasi-periods from the Eisenstein series and $t$ up to algebraic extension. The excluded values $j=0,1728$ are algebraic.

The geometric Lie algebra on the joint $k$-locus is $\mathfrak{sl}_2^m$ by the geometric argument in \cite[Lemmas 4.1 and 5.1]{ell}. Explicitly each Legendre coordinate is nonconstant, giving finite-index image on fundamental groups and Zariski dense projection to $\SL_2$. The curves are non-CM and mutually nonisogenous. The point Mumford--Tate group is the full common-determinant group, hence so is the generic group. Connected geometric monodromy is normal in the generic group. Its Lie algebra therefore contains every simple factor, by bracketing with that factor alone. The determinants are constant in geometric monodromy.

Apply \eqref{eq:ed} with $K=k(\lambda_1,\ldots,\lambda_m)$. This field need not be contained in $\E$. The correction is zero by semisimplicity. Algebraic extension preserves exponential dimension, and the last assertion follows by the pregeometry property.
\end{proof}

\begin{corollary}\label{cor:iteration}
In each of the two sequences
\[
 t_n=ie^n\quad(n\ge1),\qquad
 t_1=ie,\quad t_{n+1}=i\exp(j(t_n)),
\]
the triples $(j(t_n),j'(t_n),j''(t_n))$ are jointly exponentially algebraically independent over $\Pp$. The triples $(E_2(t_n),E_4(t_n),E_6(t_n))$ have the same property, considered separately.
\end{corollary}
\begin{proof}
Algebraic $j(t)$ implies $t\in\Pp$, since $t$ is a ratio of periods of a curve over $k$ in a suitable homology basis. In the first sequence $t_n\in\E\setminus\Pp$ since $e$ is transcendental over $\Pp$. For $n\ne m$ a fractional linear relation gives a polynomial relation on $e$ with distinct exponents $0,n,m,n+m$. Vanishing of all coefficients contradicts invertibility. Apply Theorem~\ref{th:mod} to each finite initial segment.

In the second sequence every $t_n$ lies on the positive imaginary axis by reality of $j$ there. Write $F_n$ for the exponential algebraic closure of $\Pp$ and the first $n$ modular triples, with $F_0=\E$. We have $t_n\in F_{n-1}$. Suppose the first $n$ points have transcendental invariants in distinct orbits. The omitted arguments are in $F_n$, so Theorem~\ref{th:mod} gives independence and in particular $j(t_n)\notin F_{n-1}$. If $t_{n+1}\in F_{n-1}$, taking a logarithm of $t_{n+1}/i$ contradicts this. Hence $t_{n+1}$ is outside $\Pp$ and every earlier orbit. The induction starts at $ie$. For the Eisenstein triples the same discarded coordinates are recovered recursively using the rational formula for $j$.
\end{proof}

\subsection{Prescribed Eisenstein values}
The method also applies with the roles of an argument and a value reversed. Here is one version related to \cite[Corollary 6.1]{ell} and \cite[Theorem 1.5]{goelj}. We allow an $\E$-valued prescription and retain the hypothesis on $j$.

\begin{corollary}\label{cor:eis}
Let $t_i$ be distinct modulo $\Z$, with $j(t_i)$ transcendental over $\Q$ and $E_2(t_i)\in\E$. Then the triples $(t_i,E_4(t_i),E_6(t_i))$ are jointly exponentially algebraically independent over $\Pp$.
\end{corollary}
\begin{proof}
For one point $t$ the conclusion follows from Theorem~\ref{th:mod}. Suppose $t'=Mt$ is another such point, where $M=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)\in\GL_2^+(\Q)$ and $\delta=\det M$. As in \cite[Lemma 6.2 and Section 6.4]{goelj} the function
\[
 F_M(z)=\frac{\delta}{(cz+d)^2}E_2(Mz)-E_2(z)-\frac{12c}{2\pi i(cz+d)}
\]
is a modular form of weight two for a congruence subgroup, algebraic over $k(E_4,E_6)$. Indeed the anomalous terms cancel by the weight-two transformation law, or one can factor $M$ into a matrix in $\SL_2(\Z)$ and an upper triangular rational matrix. In the latter case the function is a difference of two rescaled series with algebraic Fourier coefficients. The finite product over slash translates gives a monic relation with coefficients in $k[E_4,E_6]$.

If $c\ne0$, the displayed value at $t$ is a nonconstant rational expression in $t$ over $\E$ by its simple pole term. This contradicts the single-point independence. If $c=0$, $F_M(t)\in\E$. A polynomial relation over $k[E_4,E_6]$ at this value, together with independence of $E_4(t),E_6(t)$ over $\E$, forces $F_M(t)$ to be algebraic over $k$. Taking a primitive irreducible relation, the same independence then forces it to have this constant root identically. Thus $F_M$ is constant, hence zero by its weight. Write $Mz=uz+v$ with $u>0$. The constant and first nonconstant Fourier terms in $uE_2(uz+v)=E_2(z)$ give $u=1$ and $v\in\Z$. Consequently the points of the corollary are in distinct orbits and Theorem~\ref{th:mod} applies.
\end{proof}

\section{Towers and disjointness}\label{sec:towers}
Define three towers, all starting at $\Pp$,
\[
 F_{n+1}=\acl F_n(\exp F_n),\quad
 L_{n+1}=\acl L_n(\log L_n^\times),\quad
 P_{n+1}=\acl P_n(C_M:M\text{ over }P_n).
\]
Here $M$ ranges over ordinary mixed Nori motives with their specified embedding. Let $\infty$ denote the union of the finite stages. The ordinary period tower is indexed one lower than in \cite{mixed}.

\begin{theorem}\label{th:towers}
For $n=0,1,\ldots,\infty$ one has
\[
 P_n\cap\E=L_n,\qquad
 P_n\text{ and }\E\text{ are linearly disjoint over }L_n.
\]
Moreover $P_\infty$ and $F_\infty$ are linearly disjoint over $\Pp$.
\end{theorem}
\begin{proof}
We recall the iteration argument of \cite[Proposition 5.2]{mixed} to explain why the input over $k$ suffices. For any algebraically closed base $A$ write $\n_A(x)$ for the complexified Lie algebra of monodromy on the $A$-locus of a parameter tuple and $I_A(x)$ for the image of the discrepancy on derivations killing $A$. Initially $\n_{\Pp}(x)\subseteq\n_k(x)=I_{\Pp}(x)$ by restriction. Suppose $\n_A(x)\subseteq I_A(x)$ for every system. Adjoin finitely many constant systems at parameters $b$ over $A$. On the joint $A$-locus, every $v\in\n_A(x)$ occurs as $(v,0)$, since the added parameters are fixed. The resulting derivation kills the added matrices by \eqref{eq:delta}. All ordinary periods over $A$ are generated up to algebraic closure by these matrices, by the spreading and generation results of \cite[Section 4]{mixed}. Thus for the next field $A^+$, finite consistency gives
\[
 \n_{A^+}(x)\subseteq\n_A(x)\subseteq I_{A^+}(x).
\]
For $A=P_{n-1}$, $A^+=P_n$, apply this to paths. The divisor argument over $A$ gives the lower rank modulo $\log A^\times$, and these logarithms are themselves in $A^+$ by the Kummer comparison. This gives \eqref{eq:rs} and $D_{P_n}=\log P_{n-1}^\times$.

If $P_{n-1}\cap\E=L_{n-1}$ then $D_{P_n}\cap\E=\log L_{n-1}^\times$. Equation~\eqref{eq:intersection} gives $P_n\cap\E=L_n$ and the claimed disjointness. The base case is immediate. Take finite support at the union.

We verify the last assertion together with the next result, which gives $F_\infty$ linearly disjoint from $L_\infty$ over $\Pp$. A list in $F_\infty$ independent over $\Pp$ then stays independent over $L_\infty$, hence over $P_\infty$ by the first assertion since $F_\infty\subseteq\E$.
\end{proof}

\subsection{Allowing additional steps}
Start at $B=\Pp$. At each step take algebraic closure after one of the following operations.
\begin{enumerate}
\item Adjoin $\exp B$, called a forward step.
\item Adjoin the parameters and observed period data of systems isolated over $B$ as in Section~\ref{sec:implicit}. Require that the geometric monodromy on the $k$-locus of each added system be semisimple in its identity component, or that its local system extend to a smooth proper model after a finite cover.
\end{enumerate}
Use systems of Section~\ref{sec:input}, with full frames or the indicated rational observations. The second operation includes the Legendre case. More generally, one may allow full abelian path systems on fixed abelian varieties over $k$. Here are details for these additional systems. At a moving point $p\ne0$ choose over the generic parameter field a smooth complete-intersection curve in the abelian variety through $0,p$ by Bertini with sufficiently ample divisors, using the variety itself in dimension one. The linear systems separate first jets at the two points, so successive sections can be chosen smooth there as well as off the base locus. Weak Lefschetz gives injectivity on $H^1$, and the relative exact sequences give injectivity also for the pairs relative to $\{0,p\}$. Delete a nonempty finite divisor disjoint from the marked points to make the curve affine. Injectivity persists by localization. Apply the divisor suspension in \cite[Section 4]{mixed} to this affine pair and dualize to obtain the required homology subquotient.

These maps spread after shrinking about the generic point. They are induced by algebraic maps of pairs, projectors and tensor operations, hence commute with the Gauss--Manin connections. Differentiating a horizontal map of frames commutes with \eqref{eq:delta} because its de Rham coefficients are algebraic on the base and its Betti matrix is constant. Thus the projected discrepancy is the one for the relative homology variation, and the proof of \eqref{eq:kernel} applies. Its Betti local system extends by translation over the proper abelian variety, as in Corollary~\ref{cor:abel}. At a constant collision use the split one-motive.

Directed unions are allowed at limit stages. Count forward steps by $r$, with $r=\infty$ once infinitely many have occurred.

\begin{theorem}\label{th:forward}
At every stage the field $B$ satisfies \eqref{eq:rs} and
\[
 B\cap\E=F_r,\qquad
 B\text{ and }\E\text{ are linearly disjoint over }F_r .
\]
Moreover $B$ and $L_\infty$ are linearly disjoint over $\Pp$.
\end{theorem}
\begin{proof}
Each forward step is a collection of isolated Kummer equations $\log y=b$ on local branches, with $b\in B$. Endpoints $1$ require no adjunction. Every finite list of coefficients lies in a finite earlier construction. Thus Theorem~\ref{th:implicit} applies, using finite support also at limits.

We first show that a step of the second kind preserves all available test path directions. Take a finite construction including the test paths. Group all forward and test paths into one Kummer projection, and all systems extending over proper models into a second projection. The latter have zero monodromy on boundary loops on a common smooth compactification after a finite cover. Indeed take a common extension of the function fields for the finite covers, then resolve the rational maps to the proper models. Boundary loops span the Kummer projection by the divisor argument. Thus on these two projections every Kummer vector is available with zero proper component.

The joint projection $\mathfrak s$ of the semisimple blocks is semisimple since its radical projects to solvable ideals in each factor. Lift the preceding vectors to $(s,0,v)$ in the three projections. The image $I$ in $\mathfrak s$ of the kernel on the proper projection is an ideal containing $s$. Since $[\mathfrak s,I]=I$, bracketing arbitrary lifts with lifts in that kernel gives $(I,0,0)$ in the linear span. We can subtract $(s,0,0)$. Thus every Kummer vector is available with zero on all other blocks. This argument applies on the full joint $k$-locus, without any independence hypothesis on the parameters.

Consequently after freezing the old data the only constraints on test paths are the zero conditions at the old forward paths. Indeed those conditions are necessary, and the simultaneous zero on all non-Kummer blocks just proved is sufficient by \eqref{eq:kernel}. Adding more systems of the second kind changes neither these constraints nor the old Kummer projection, by dominance. Infinite lists follow by the finite consistency argument. In particular such steps leave $D_B$ unchanged.

For a forward step $A\to B=\acl A(\exp A)$ the new differential quotient over $A$ kills exactly the span of $\omega_A(a)$ for $a\in A$. Equation~\eqref{eq:rs} at $A$ gives $D_B=A$, since $D_A\subseteq A$. Thus \eqref{eq:intersection} gives
\[
 B\cap\E=\acl\big((A\cap\E)(\exp(A\cap\E))\big).
\]
A step preserving $D_B$ preserves the intersection by the same formula of Theorem~\ref{th:intersection}. This proves the first assertions by induction and directed union, since $F_\infty$ is closed under exponentiation.

Put $U=\log\Pp^\times$. We have $B\cap U=\LL$ throughout. Initially this follows from $D_{\Pp}=\LL$. At a step preserving $D_B$ use $B\cap U=D_B\cap U$, and at a forward step use $D_B=A$. To finish, observe that
\[
 V(L_{n+1})=W(\log L_n^\times).
\]
This follows by induction from $\diff u=\omega_{\Pp}(u)+\diff y/y$ for $e^u=y\in L_n^\times$ and nesting. If $B$ and $L_n$ are linearly disjoint over $\Pp$, then $D_B\cap\log L_n^\times=\LL$, since the endpoints lie in $B\cap L_n=\Pp$. By \eqref{eq:span} the intersection of $V(B)$ and $V(L_{n+1})$ is zero. This proves linear disjointness at the next stage. The base case is immediate and the union follows by finite support.
\end{proof}

\noindent
For example $\log(2\pi)$ stays transcendental even after all the indicated operations. More generally the logarithms of elements of $\Pp^\times$ multiplicatively independent modulo $k^\times$ remain algebraically independent, by the path rank over $\Pp$ and disjointness.

\section{Limits of the change of field}\label{sec:limits}
\subsection{One extra constant}
For any $a\notin\Pp$, the rank in \eqref{eq:rs} with the \emph{original} denominator $\LL$ survives over $\acl\Pp(a)$ on every tuple if and only if $a\notin\E$. Indeed passing to that field kills the line $\C\,\diff a$ in $\Om_{\C/\Pp}$. This line meets $W(\C)$ nontrivially exactly when every exponential derivation over $\Pp$ kills $a$. More generally the full original rank survives over a field $B\supseteq\Pp$ precisely when every finite tuple from $B$ has exponential dimension over $\Pp$ equal to its transcendence degree over $\Pp$, by the same intersection test.

Article XXIX \cite[Proposition 37.2 and Corollary 131.2]{atc} supplies, as a separate input, algebraic independence of Euler's constant $\gamma$ and $\log(2\pi)$ over a field containing the ordinary periods. Thus the test applies to $a=\gamma$. It leaves open whether $\gamma\in\E$. For every field $B$ in Theorem~\ref{th:forward} at most one $c\in\Pp$ has $\gamma+c\log(2\pi)\in B$, by subtraction. This last observation holds for any fixed constant in place of $\gamma$. In the companion manuscript \emph{Algebraic independence under iterated exponential inversion and applications to Euler's constant} we treat fields built from inverse exponential equations and describe the loss of rank on individual tuples. Neither result is needed here.

\subsection{An arbitrary coordinate can fail}
Take $B=\acl\Pp(e+e^{\sqrt2})$. By \eqref{eq:rs} over $\Pp$ and Hermite--Lindemann the two exponentials are algebraically independent there. Over $B$ their joint transcendence degree is one, but no nontrivial integral monomial lies in $B$. Indeed $X^a(s-X)^b$ for $s=e+e^{\sqrt2}$ has orders $a,b$ at $0,s$ and is nonconstant unless both vanish. Here $X=e$ is transcendental over $B$. Thus $r_{D_B}(1,\sqrt2)=2$, contradicting \eqref{eq:rs} for this field. The rational stabilizer condition on observed data is substantive.

The comparison in this paper concerns ordinary geometric systems. Extending the results to irregular exponential motives would require a joint numerical comparison including the relevant irregular data. A comparison of functions over a varying base alone would not supply \eqref{eq:comparison} at the specified complex point.

\end{document}